\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{upquote,lmodern,microtype,amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true,allcolors=blue!50!black,
pdftitle={Exceptional equations and effective enumeration for magic squares of squares},
pdfauthor={Christopher D. Long}]{hyperref}
\usepackage{bookmark}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\Q}{\mathbb Q}
\newcommand{\PP}{\mathbb P}
\newcommand{\OO}{\mathcal O}
\newcommand{\disc}{\operatorname{disc}}
\newcommand{\rd}{\operatorname{rd}}
\newcommand{\Sg}{\mathcal S}
\newcommand{\J}{\mathcal J}
\newcommand{\U}{\mathcal U}
\newcommand{\R}{\mathcal R}
\newcommand{\F}{\mathcal F}
\newcommand{\cI}{\mathcal I}
\newcommand{\code}[1]{\texttt{\small #1}}
\newcommand{\oaibase}{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/}
\newcommand{\repobase}{https://github.com/long-mathematics/magic-square-of-squares/blob/394149dbfddcf76944da6e158188568cc4f84f05/}
\title{Exceptional equations and effective enumeration\\ for magic squares of squares}
\author{Christopher D. Long\\[3pt]\small\href{https://orcid.org/0009-0002-7614-381X}{ORCID 0009-0002-7614-381X}}
\date{12 December 2026}
\hypersetup{allcolors=blue!50!black}
\begin{document}
\maketitle
\begin{abstract}
We study equations containing the rational points of the surface of
$3\times3$ magic squares of squares. On the chart with central root one,
the least degree of a nontrivial such equation is $4+4\delta$, where
$\delta$ is the least weighted degree of a relation on two invariants of
the distinct squares. We prove this identity without a finiteness
assumption, allowing infinite degree. We also give a conditional algorithm
to list the distinct squares with nonzero center over any given number
field, up to common square scaling. Assuming the prescribed-constant
form of effective Vojta stated by OpenAI and Carlson's curve
classification, one surface equation and finitely many curve equations
suffice. The same calls work simultaneously under bounds on the degree
and root discriminant of the field of the normalized roots. We give
explicit data for the surface call. No output equation is known to us
for this call, and existence over the rationals remains open.

\smallskip
\noindent\textit{MSC 2020.} 11D45, 14G05, 11G50, 14Q10.
\end{abstract}

\section{Two questions about exceptional equations}

Can a $3\times3$ grid of nine distinct positive integer squares have
the same sum on its three rows, three columns and both diagonals?
If the sum is $M$, adding the four lines through the center gives
$4M=3M+3E$, where $E$ is the central entry. Thus $M=3E$.
Opposite entries therefore sum to $2E$. Writing the upper corners as
$E+A$ and $E+B$ determines the grid
\begin{equation}\label{grid}
\begin{pmatrix}
E+A&E-A-B&E+B\\
E-A+B&E&E+A-B\\
E-B&E+A+B&E-A
\end{pmatrix}.
\end{equation}
A rational example with distinct nonzero entries gives an integer example by clearing root
denominators. Dividing the roots by their common gcd gives a primitive
example. Conversely an integer example gives a rational one.

Let $L=\{-1,0,1\}^2$, $o=(0,0)$ and $L^*=L\setminus\{o\}$.
On the chart $E=1$ choose central root 1. The other eight roots satisfy
\begin{equation}\label{cells}
 z_{ij}^2=1+ia+jb,\quad (i,j)\in L^*,\qquad a=A/E,\quad b=B/E.
\end{equation}
Here $a=z_{10}^2-1$ and $b=z_{01}^2-1$. Write $W$ for this affine
surface in the eight root coordinates. An \emph{exceptional equation}
over $\Q$ will mean a polynomial in these coordinates which vanishes
at every point of $W(\Q)$ but is nonzero in $\Q[W]$. The repeated
entries matter in this definition.

How small can such an equation be? Put
\[
 s=a^2+b^2,\qquad p=a^2b^2,
\]
and let $\Sg$ consist of the pairs $(s,p)$ obtained from points of
$W(\Q)$ with nine distinct entries. These pairs parametrize the
grids up to the eight symmetries of the square, since $a^2,b^2$ are
the roots of $T^2-sT+p$ and the grid symmetries act by all signed
permutations of $a,b$. Give $s,p$ weights $1,2$, respectively. Let
$\delta$ be the minimum weighted degree of a nonzero polynomial over
$\Q$ vanishing on $\Sg$. Use $+\infty$ for an absent minimum.

\begin{theorem}\label{minimum}
The least total degree in the roots of an exceptional equation is
$4+4\delta$. In particular, an exceptional equation of degree at most
seven exists if and only if there is no distinct square over $\Q$.
\end{theorem}

The proof gives the entire filtered space of equations. It also explains
why one low-degree coefficient of a large equation can suffice.
The identity does not assert that a small equation can be found.

Our second question is how to turn an algorithm producing an exceptional
equation into an algorithm listing all solutions. Over a number field
$K$, consider ordered grids of pairwise distinct elements of
$\{x^2:x\in K\}$, with nonzero center, modulo multiplication by a common
element of $K^{\times 2}$. An off-center zero is allowed. For a
normalized grid define $F=\Q(z_{ij}:(i,j)\in L^*)$ in a fixed
algebraic closure. The choices of signs do not affect $F$. The field
generated by the entries alone can be smaller. Put
$\rd(F)=|\disc F|^{1/[F:\Q]}$.

\begin{theorem}\label{effective}
Assume the prescribed-constant assertion of \cite[Theorem A]{OAI}
and the classification in \cite[Theorem 1.1]{C}. Given positive
integers $r,H$, one can list exactly the normalized distinct grids with
nonzero center whose root fields satisfy
\[
 [F:\Q]\le r,\qquad \rd(F)\le H.
\]
The procedure uses one application of the first assertion on a surface
over $\Q$ and finitely many applications on curves over $\Q$.
Consequently there is a uniform algorithm taking a number field $K$
as input and listing the square-scaling classes over $K$. Over
$\Q$ this lists all primitive integer solutions.
\end{theorem}

\subsection{Relation to earlier work}
Bruin, Thomas and V\'arilly-Alvarado proved algebraic
quasi-hyperbolicity of the magic-square surface \cite[arXiv v3, Theorem~1.5]{BTV}.
Auel and Singer described its canonical bundle and the zero-center
section \cite[Lemma 1.1 and Propositions 3.3--3.4]{AS}. Carlson's
classification, which includes the genus-zero result credited there
to Dzoba, gives finiteness over $\Q$ under non-density
\cite[Corollary 1.3]{C}. In particular, the qualitative conclusion is
already a consequence of that work and the strong Bombieri--Lang
statement in \cite[Theorem C]{OAI}.

There is also an earlier route to conditional enumeration. The December 9
research note \cite{Long} specializes the projective height statement
announced by Alp\"oge and a collaborator \cite{Alp} to give a
conditional finite search bound over $\Q$. The present argument uses
a different input. The dimension descent in the discussion of
\cite[Theorem B]{OAI} suggests applying Theorem A repeatedly. Here
the known exceptional curves and the globally generated canonical
bundles permit exact height presentations at both positive dimensions.
This point matters because the discussion following Theorem C in
\cite{OAI} explicitly leaves general effective finiteness on the
geometric open unresolved. Our argument does not require computing
that open in general.

\section{The filtered ideal of rational points}\label{ideals}

The affine ring has a presentation
\[
 \R=\Q[a,b,z_\ell\ (\ell\in L^*)]/
 (z_{ij}^2-1-ia-jb:(i,j)\in L^*).
\]
Eliminating $a,b$ identifies it with $\Q[W]$. The monic relations
give a free $\Q[a,b]$-basis $z_S=\prod_{\ell\in S}z_\ell$ indexed by
$S\subseteq L^*$. Let $\F_d\R$ be the image of the polynomials of
total root degree at most $d$. Let $\J$ be the ideal of functions
vanishing on $W(\Q)$ and let $\cI$ be the ideal of $\Sg$ in $\Q[s,p]$.

\begin{lemma}\label{sign}
A function $f=\sum_S z_S f_S(a,b)$ belongs to $\J$ precisely when
every $f_S$ is divisible by $ab$ and each $f_S/(ab)$ vanishes at all
the coefficient pairs of distinct rational squares.
\end{lemma}

\begin{proof}
No rational point on the chart has a zero root. Its opposite would
have square 2. For any admissible pair, the $2^8$ independent sign
choices therefore give $2^8$ points. Multiply the value of $f$ at each
choice by the product of the chosen signs in $S$ and sum. The result
is $2^8 z_S f_S(a,b)$ for the original roots. Thus vanishing of $f$
is equivalent to simultaneous vanishing of every coefficient.

On $a=0$ there are infinitely many admissible $b$, as one sees from
\[
 b=\frac{4t(1-t^2)}{(1+t^2)^2},\qquad
 1\pm b=\left(\frac{1-t^2\pm2t}{1+t^2}\right)^2,\quad t\in\Q .
\]
The same holds on $b=0$, so $ab$ divides every coefficient. Conversely
all repeated rational grids lie on these axes. Indeed, off the axes a
collision forces $a/b$ to be one of $\pm1,\pm2,\pm1/2$ by subtraction
in \eqref{cells}. Up to signs and interchange the two steps
are $c,c$ or $c,2c$ for some $c\ne0$. The five terms $1+kc$
for $-2\le k\le2$ are therefore rational squares,
contrary to Fermat's four squares theorem \cite{Fermat}. This proves
both implications.
\end{proof}

\begin{proposition}\label{formula}
Set $x=a^2$, $y=b^2$. Write $\cI_{\le m}$ for elements of weight
at most $m$, including zero, with the space zero for $m<0$. Then
\begin{equation}\label{direct}
\J\cap\F_d\R=
 \bigoplus_{\substack{S\subseteq L^*\\ i,j,k\in\{0,1\}}}
 z_S\,ab\,a^i b^j x^k\,
 \cI_{\le \lfloor(d-|S|-4-2i-2j-4k)/4\rfloor}.
\end{equation}
\end{proposition}

\begin{proof}
Separate a polynomial in $a,b$ into four parity classes over
$\Q[x,y]$. In each class use $y=s-x$ and $x^2=sx-p$ to obtain
$u(s,p)+xv(s,p)$. This representation is unique. Interchanging $x,y$
in a zero expression gives $(x-y)v=0$ by subtraction, and $s,p$ are
algebraically independent since $x,y$ are integral over $\Q[s,p]$.

Apply this procedure to $f_S/(ab)$ in Lemma~\ref{sign}. All four sign
choices of $a,b$ occur for a distinct grid, so each parity class
vanishes separately. Its monomial factor is nonzero. Interchanging
$a,b$ gives both $u+xv=0$ and $u+yv=0$ at the invariant pair. Since
$x\ne y$, we get $u=v=0$ there. Conversely these vanishings suffice
by the lemma. This proves the direct sum before imposing degrees.

Reducing squares in a root polynomial of degree $d$ gives
$|S|+2\deg f_S\le d$ for each nonzero coefficient. Division by $ab$
removes four units of root degree. Separating parities and reducing
$x^2$ preserve the grading in which $a,b$ cost two, $x,y,s$ cost
four and $p$ costs eight. This gives exactly the indicated bounds.
Conversely substituting the root expressions for $a,b$ in every
summand respects these bounds. Thus no cancellation can lower the
required filtration index.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{minimum}]
A nonzero summand requires $d\ge4+4\delta$. For finite $\delta$ the
function $ab\,g(s,p)$ attains the bound for any nonzero relation $g$
of minimum weight. If there is no relation, \eqref{direct} gives
$\J=0$. A nonzero constant is a relation precisely when $\Sg$ is
empty.
\end{proof}

\begin{corollary}\label{small}
If a nonzero coefficient $f_S$ of an exceptional equation has
ordinary degree at most three in $(a,b)$, then $\Sg$ is empty. If
its degree is at most five and $\Sg$ is nonempty, then all distinct
grids have the same rational value of $s$.
\end{corollary}
\begin{proof}
After division by $ab$, some nonzero $u$ or $v$ in the proof has
weight at most $\lfloor(\deg f_S-2)/2\rfloor$. For weight at most
one it is a linear combination of $1,s$.
\end{proof}

If $\Sg$ has $N<\infty$ elements, then for integers $m\ge0$ interpolation gives
$\delta\le m$ whenever $\lfloor(m+2)^2/4\rfloor>N$, since the
left side counts the monomials $s^i p^j$ with $i+2j\le m$.
For example, a nonempty set on one line $s=c$ has $\delta=1$,
irrespective of its size. The converse direction of
Theorem~\ref{minimum} warns against assuming that finding a valid
equation of degree at most seven is easier than the original question.

\section{A common exceptional set over varying fields}

We specify the external hypothesis used for the computation. For a
smooth proper integral variety $T/\Q$ of positive dimension use empty
boundary, with homogeneous contact test $1=0$ in a projective
embedding when $T$ is projective. No place contributes to that test.
For a line bundle generated by sections $s_0,\ldots,s_N$, use the
absolute logarithmic height of the point $[s_0:\cdots:s_N]$.
This is an allowed presentation in \cite[Theorem A]{OAI} by subtracting
the height of the trivial bundle with generator 1.

\begin{lemma}\label{cut}
Assume \cite[Theorem A]{OAI}. Suppose $T/\Q$ is smooth, projective,
integral and positive dimensional with big and globally generated
canonical bundle $\omega_T$. Given the equations, generating sections
and their presentations, one can compute a proper closed subset of $T$
containing every algebraic point $P$ whose residue field $F=\Q(P)$
has $[F:\Q]\le r$ and $\rd(F)\le H$.
\end{lemma}

\begin{proof}
Use $\omega_T$ as the big error bundle as well. Give both occurrences
the very same presentation, with height $h\ge0$. Choose
$\varepsilon=1/2$ and prescribe the integer constant $C=-b_H$, where
$b_H$ is the number of binary digits of the positive integer $H$.
The cited theorem allows this choice at the expense of changing
the exceptional set. At a point of the indicated degree outside the
computed set it would give
\[
 \tfrac12 h(P)\le \frac{\log|\disc F|}{[F:\Q]}-b_H
 \le\log H-b_H<0,
\]
since $H<2^{b_H}$ and $\log 2<1$. The second inequality uses the
root discriminant bound. This is impossible.
\end{proof}

The precise presentations remove any unknown bounded term. The
theorem requires integrality, but explicitly allows failure of
geometric integrality. This permits the curve computations to stay
over $\Q$.

\subsection{The surface}
In $\PP^8$ write $V$ for the projective root surface. Its six
defining quadrics are
\begin{equation}\label{quadrics}
 z_{ij}^2=(1-i-j)z_o^2+i z_{10}^2+j z_{01}^2
 \qquad ((i,j)\in L\setminus\{o,(1,0),(0,1)\}).
\end{equation}
It maps finitely to the plane of $[E:A:B]$ by the squared entries.
The eight affine linear forms in \eqref{cells} are independent modulo
squares in $\overline\Q(a,b)^\times$ by their orders on their
respective lines. Thus the generic algebra of the free module
in Section~\ref{ideals} is a field even after extending the constants
to $\overline\Q$. This proves geometric integrality on the chart.
The complement has dimension one by finiteness. The six quadrics
have the expected codimension, so the complete intersection has no
embedded components and is geometrically integral.

Write $\rho:X\to V$ for the resolution by blowing up the nodes.
For clarity, a cell line in the plane is given by $E+iA+jB=0$.
At a geometric point take a nonzero root as unit. The nonvanishing
roots amount locally to \'etale extensions. One or two vanishing
forms are independent local parameters or part of such a system,
so the cover is smooth there. Three vanish exactly at a concurrence
corresponding to a collinear triple of labels. These are the three
rows, three columns and two diagonals of the label array. No four
are collinear. The three root coordinates satisfy a nondegenerate
diagonal quadratic equation, since the dependency of their forms
has all coefficients nonzero. This gives an ordinary double point
at each of $2^5$ lifts of each concurrence. Thus there are 256 nodes.
The resolution is crepant and adjunction gives
\[
 \omega_X\simeq \rho^*\OO_V(12-9)=\rho^*\OO_V(3)
\]
as in \cite[Lemma 1.1]{AS}. This bundle is big, and the nine cubics
$z_\ell^3$ pulled back from $V$ generate it. Their height is three
times the root height.

Let $\U\subset X$ correspond to distinct entries with $z_o\ne0$.
Every node has repeated zeros, so $\rho$ is an isomorphism over the distinct locus. The classification
\cite[Theorem 1.1]{C} lists the geometric curves of genus at most one
on $X$. The exceptional curves map to nodes, the 128 conics downstairs
lie over $AB=0$, and the 16 genus-one curves lie over $E=0$.
Consequently every geometric curve meeting $\U$ has geometric genus
at least two.

\subsection{The algorithm}
\begin{proof}[Proof of Theorem~\ref{effective}]
Apply Lemma~\ref{cut} to $X$ and retain the part of the resulting
set in $\U$. Take its reduced closure in $X$ and decompose it over
$\Q$. This discards components missing $\U$. The components have
dimension at most one. Keep all isolated points and, separately, the
singular locus of the reduced curve union. These are finite schemes.
In particular this step includes intersections of different geometric
components, even ones conjugate over $\Q$.

For each integral curve component $C$ over $\Q$ take its projective
normalization $\nu:\widetilde C\to C$. It is smooth over $\Q$.
All geometric components of $C$ meet $\U$ by Galois transitivity.
The base change of $\widetilde C$ to $\overline\Q$ is a disjoint
union of smooth curves of genus at least two. On each, the canonical
bundle has positive degree and is generated by sections. Indeed,
Riemann--Roch \cite[Tag 0BS6]{Stacks} gives $h^0(\omega(-P))=g-1$ since $h^0(\OO(P))=1$
for a point on a curve of positive genus. Formation of global
sections commutes with field extension, and generation descends.
Hence $\omega_{\widetilde C}$ is big and globally generated.

Apply Lemma~\ref{cut} with the same $r,H$ to each $\widetilde C$.
A proper closed subset of an integral projective curve is finite.
Include the entire omitted chart complement if the output is given
on one affine open. Map the finite sets back to $X$. Outside the
singular locus already recorded the normalization is an isomorphism,
so no degree or discriminant changes at the lifting step. Requiring
a lift of a singular point with unchanged field would be unjustified.

Here are details on effectivity of the auxiliary steps. Decomposition,
saturation and elimination use polynomial ideal algorithms
\cite{GTZ}. One can normalize on standard affine charts \cite{GLS}
and glue in the common function field, since normalization commutes
with localization. The normalization is finite over the projective
curve. A sufficiently high power of the pullback of a very ample
bundle embeds it. Enumerate finite tuples of sections for all powers in parallel
on the finite affine cover, checking generation, separation of geometric points
and injectivity on tangent spaces by polynomial calculations. For
the last two tests one checks emptiness of the failure loci off the
diagonal and in the projectivized tangent bundle, respectively.
These tests suffice for a proper smooth curve \cite[Tag 0E8S]{Stacks}. Likewise enumerate
finite tuples of local expressions in the modules of differentials,
check equality on overlaps, and test generation by the vanishing of
the cokernel on each chart. A generating tuple exists, so this search
terminates. A principal affine open where one section generates
gives coordinate expressions by dividing the others by it. The
same chart can be shrunk to trivialize the embedding coordinates.
All these tests take place over $\Q$.

Reduce the resulting finite schemes, factor their coordinate algebras
and recover all conjugates in $\overline\Q$. Retain only points in
$\U$ satisfying the degree and root discriminant tests, the latter
using $|\disc F|\le H^{[F:\Q]}$. Normalize the central root to one,
square the coordinates and remove duplicates. In particular, the discriminant calculation is finite:
for an order generated by an integral primitive element, its trace
dual contains the ring of integers and the quotient by the order is
finite. Testing integrality of coset representatives yields an
integral basis by lattice arithmetic. This computes the asserted list.

For a given number field $K$, choose $r=[K:\Q]$ and, for example,
$H=|\disc K|$. For any subfield $F$ the discriminant tower identity \cite[Proposition 12.27]{Suth}
\[
 |\disc K|=|\disc F|^{[K:F]}
             N_{F/\Q}(\mathfrak d_{K/F})
\]
gives $\rd(F)\le\rd(K)\le H$, where $\mathfrak d_{K/F}$ is the
relative discriminant ideal. Find all embeddings of each output
root field into $K$ by factoring a defining polynomial over $K$,
and again remove duplicate grids. The root field in this test ensures that all entries have square
roots in $K$. Division by the central entry is allowed because
it is a nonzero square. It selects exactly one grid in each scaling
class and uses no principal ideal hypothesis. Over $\Q$ clearing
denominators and removing the common root gcd gives the unique
positive primitive representative.
\end{proof}

\section{Explicit data for the surface calculation}

Here we describe the finite request in the encoding of
\cite{Solver}. Number the labels $0,\ldots,8$ in lexicographic order,
so the central root has index 4. These single indices are distinct
from the paired subscripts in \eqref{quadrics}. Use the identity
modification of $X$, the primitive element $0$ of $\Q$ with minimal
polynomial $T$, and one patch, given by the six quadrics and
\begin{equation}\label{patch}
 z_4=1,\qquad t z_0 z_8=1 .
\end{equation}
It contains the all-ones point and avoids every node since every
collinear triple meets $\{0,4,8\}$. For $\Q$ it contains every point
of $W(\Q)$. Over other fields, points with $z_0z_8=0$ must be kept
in the exceptional set. Its contribution from outside the patch is
cut out by $z_4 z_0 z_8=0$ on $X$. For example, $a=1/4$, $b=3/4$
give the nine distinct entries $k/4$ for $0\le k\le8$, all squares
over $\Q(\sqrt2,\sqrt3,\sqrt5,\sqrt7)$. This grid has $z_0=0$.
The surface algorithm therefore includes the omitted locus.

\subsection{A projective contact presentation}
Although the boundary is empty, the homogeneous test in the
specification asks for a closed embedding of $X$. The root map
contracts the exceptional curves. Let $\mathcal H$ consist of the
four-subsets of labels which meet every collinear triple, and put
$m_H=\prod_{\ell\in H}z_\ell$ for $H\in\mathcal H$.
There are 28 such subsets. The finite checks needed below can be
reproduced by the following pseudocode, where the labels have their
two integer coordinates.
\begin{quote}\small\ttfamily
T = all 3-subsets with determinant of rows (1,i,j) zero\\
H = all 4-subsets meeting every member of T\\
assert size(T) = 8 and size(H) = 28\\
for each pair P: assert some h in H misses P\\
for each t in T and i in t: assert some h in H meets t in \{i\}
\end{quote}
Away from the nodes at most two coordinates vanish, so the pair
test excludes any further base points. At a node with vanishing
triple $T$, the last test gives each of the three vanishing
coordinates times a unit as a local generator. Every quartic in the
list belongs to their ideal, which is the maximal ideal by the local
node description. Thus the base ideal sheaf defines precisely the
reduced node scheme. The graph closure of the quartic map is its
blowup, by the Rees algebra description of a blowup \cite[Tag 01OF]{Stacks}. The graph in
$\PP^8\times\PP^{27}$ followed by the Segre embedding gives a closed
embedding of $X$ with 252 coordinates. On the chosen patch they
are simply $z_k m_H$. Over a node the graph records a limiting direction even
though all quartics vanish.

Use these coordinates and the single constant polynomial 1 for the
contact test, with no finite places omitted. Use the cubics and the
one-element tuple $(1)$ for both height presentations, with parameters
$r,1/2,-b_H$ from Lemma~\ref{cut}. For rational points these are
$1,1/2,-1$. Only a constant number of section recipes is needed,
independently of the field bounds.

\subsection{From an output to invariant equations}
The specified output is a polynomial $P(z,t)$ on the patch, with the
complement also excluded. Write $m=\deg_t P$. On setting $z_4=1$,
\[
 f=(z_0z_8)^m P(z,1/(z_0z_8))
\]
is a root polynomial of degree at most $\deg P+2m$. It is nonzero
in $\R$ by properness. Since every rational point of $W$ is in the patch
and violates the height inequality, $f\in\J$. One can reduce its
individual monomials by \eqref{cells} and collect them according to
the parities of their eight root exponents. This computes the 256
coefficients in Lemma~\ref{sign} without forming a product over the
sign group. Each resulting invariant coefficient in \eqref{direct}
is a necessary equation. If they leave curves in the invariant
plane, lift them back to the root surface before using Carlson's
theorem. A plane image may have smaller genus.

The specification \cite{Solver} gives existence of a partial recursive
function halting on valid inputs. The proof search described in
\cite{OAI} has no stated running-time bound. Lean type-checked the
rational input against the published definitions. A type check alone
does not establish the semantic predicate for this variety.
The argument for the encoding is given above. We have neither run the proof search nor obtained its output.

\section{Why the center and field restrictions matter}

The zero-center exception is essential. Auel and Singer
\cite[Propositions 3.3--3.4]{AS} identify the elliptic components
and prove infinitude over $\Q(\sqrt{-1},\sqrt d)$ for congruent
numbers $d$. We give an elementary recurrence illustrating the
phenomenon for $d=7$.

Set $K=\Q(\sqrt{-1},\sqrt7)$, $E=0$, $A=1$, $B=u$.
The entries are $0,\pm1,\pm u,\pm(1+u),\pm(1-u)$. At $u=9/16$
all are squares in $K$ since $1+u=25/16$ and $1-u=7/16$.
Replace $u$ successively by
\[
 u'=\frac{4u(1-u^2)}{(1+u^2)^2}.
\]
If $u,1+u,1-u$ are squares, so is $u'$, and
\[
 1\pm u'=\left(\frac{1-u^2\pm 2u}{1+u^2}\right)^2.
\]
Starting at $v_2(u)=-4$, the next valuation is $6$, and each
subsequent step adds two. In particular the rational parameters
avoid $0,\pm1,\pm2,\pm1/2$, precisely the finite collision values.
They give infinitely many distinct normalized ordered grids.
When $K$ has a real embedding, a zero center instead forces every
entry to vanish by the opposite-pair equations.

Finally the degree bound alone cannot replace both bounds in
Theorem~\ref{effective}. Choose $a,b$ independently by the rational
parametrization of Lemma~\ref{sign} in a small positive real interval.
Choose them off the finitely many lines giving collisions. The four
roots of $1\pm a,1\pm b$ are rational. The other four square roots
of $1\pm a\pm b$ generate totally real extensions of degree at most
16. These give infinitely many grids, even a Zariski dense set in
the parameter plane. A stronger degree-eight construction appears
in \cite{Orb}. Thus our common exceptional-set assertion genuinely
uses arithmetic information beyond degree.

\section{Scope and provenance}
The first theorem follows from an identity of filtered polynomial spaces. The
second is conditional on the two cited recent preprints. Neither the
existence of a distinct rational grid nor its impossibility follows
from the calculations reported here. The accompanying
\href{https://github.com/long-mathematics/magic-square-of-squares}{research repository}
contains the input generator and checks on synthetic equations.
The author directed the research and reports partial human understanding,
covering the statements and results. OpenAI Codex generated most of the text
and assisted with mathematical arguments, code, literature checks
and preparation of the manuscript. No full human verification of
the proofs or formal verification of this paper is claimed.

\end{document}